\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\G}{\mathcal G}
\newcommand{\cf}{\mathcal N}
\newcommand{\dF}{d_F}

\newcommand{\SPD}{\operatorname{SPD}}
\newcommand{\op}{\mathrm{op}}

\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\artanh}{artanh}

\title[Intrinsic Fourier geometry of Gaussian laws]{Intrinsic Fourier Geometry of Gaussian Laws}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{DOI: \href{https://doi.org/10.5281/zenodo.23406541}{10.5281/zenodo.23406541}.}
\date{16 October 2026}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={Intrinsic Fourier Geometry of Gaussian Laws},pdfsubject={DOI: 10.5281/zenodo.23406541},pdfkeywords={Gaussian laws; Fourier geometry; intrinsic length; geodesics}}
\begin{document}
\begin{abstract}
On the manifold of nondegenerate Gaussian laws we study the intrinsic length metric induced by the supremum norm of differences of characteristic functions. The Fourier embedding gives a reversible location--covariance tangent norm. In one dimension, its radial maximization yields an explicit Finsler model and globally minimizing location--scale geodesics, including a closed integral expression for equal endpoint variances and a unique scalar equation for general endpoints. The equal-variance distance is strictly increasing and concave and has logarithmic growth with an explicit constant. In arbitrary dimension, a Gaussian block carrying both mean and covariance variation combines with a covariance-only block by an exact maximum of intrinsic distances. This gives a spectral/Krylov reduction and precise formulas for relative-covariance eigenvector classes. A reflection argument also determines the exact distance to the set of Gaussians with prescribed terminal mean and freely varying terminal covariance. We establish existence and nonuniqueness results for minimizers. The direct Fourier metric, the intrinsic metric, and the classical Thompson covariance geometry are kept distinct.
\end{abstract}
\maketitle
\section{A geometric question from characteristic functions}
For a probability law $P$ on $\R^d$, write $\varphi_P$ for its characteristic function. A uniform difference of characteristic functions defines the extrinsic metric
\[
 d_F(P,Q)=\sup_{t\in\R^d}|\varphi_P(t)-\varphi_Q(t)|.
\]
Here the object of interest is different: the shortest length measured by $d_F$ along the finite-dimensional manifold of \emph{nondegenerate Gaussian laws}. This intrinsic distance can grow without bound even though $d_F(P,Q)\le2$. The distinction is essential: this paper does not introduce the uniform Fourier dependence measure against the product of marginals introduced in a 2022 preprint and subsequently studied in~\cite{Daniusis2022,Daniusis2025}, nor reassert the Gaussian canonical-correlation statement appearing in~\cite{MartinevskiP07}.

A covariance-only path is governed by the well-known Thompson geometry of positive-definite matrices~\cite{Mostajeran2024}; a location--scale path has a genuinely different, reversible Finsler norm. Our first question is whether its geodesics can be described exactly, rather than estimated by a Fisher--Rao or Wasserstein proxy. The key is a conserved horizontal momentum in dimension one, followed by a maximum-product identity that eliminates passive covariance directions in all dimensions.

\paragraph{Main results and proof mechanism.}
The intrinsic tangent norm is obtained by differentiating the Gaussian Fourier embedding. After a scalar reduction its radial maximum yields a strongly convex homogeneous norm; the geodesics have one possible height apex and admit a single algebraic parameter. For products with a covariance-only factor, the squared frequency expression is convex in the proportion of frequency energy allocated to that factor; this produces an exact \emph{maximum} of two distances. The resulting spectral/Krylov reduction is dimension-free. We give analytic proofs of these facts below.

\section{The main geometric conclusions}
The elementary inequality $d_F(P,Q)\le2$ does not constrain the length of a path inside the Gaussian manifold: an extrinsic chord can be short while the shortest Gaussian route is long. Two features of the resulting intrinsic geometry drive the results here.

\paragraph{A universal scalar distance.}
In the standardized location-shift problem the exact distance is a single increasing function $\mathfrak d(a)$, independent of the ambient dimension. In the scalar case, its unique minimizing curve increases its standard deviation, transports the mean, and then reverses the scale change; in higher dimensions minimizing paths need not be unique. Even arbitrarily small nonzero mean shifts make the constant-covariance segment nonminimal. The formula in Theorem~\ref{thm:equal} and the arbitrary-endpoint construction in Theorem~\ref{thm:general} are global minimizing statements, not just the solution of a formal geodesic equation. In particular,
\[
 \mathfrak d(a)<\frac{a}{\sqrt e}\ (a>0),\qquad
 \mathfrak d(a)=\frac4e\log a+C_F+O(a^{-2})\ (a\to\infty).
\]
The logarithmic growth comes from allowing the Gaussian scale to increase during transport; it would be missed by evaluating the Fourier distance of only the two endpoints.

\paragraph{A maximum, not a sum, for independent components.}
A second striking phenomenon is that the cost of a covariance-only block can be absorbed by a simultaneous mean--covariance motion in another block. Theorem~\ref{thm:product} says that the intrinsic cost is the \emph{maximum} of the component costs. The proof uses convexity in the allocation of frequency energy and an equal-speed synchronization of the two component paths. Neither covariance commutativity nor a claim about the direct Fourier distance is involved.

\paragraph{Spectral reduction of an arbitrary pair.}
After whitening one endpoint covariance, only relative-covariance eigenspaces seen by the mean displacement participate in the mixed problem. The other eigenspaces contribute a single Thompson cost (Theorem~\ref{thm:krylov}). Thus the dimension relevant to the \emph{distance value} may be much smaller than the ambient dimension; the theorem deliberately does not classify all minimizing curves from the reduced endpoint data.

\paragraph{A free terminal covariance and a projection boundary.}
A further consequence is the exact distance to the whole Gaussian fibre with
prescribed terminal mean and unrestricted terminal covariance: it equals half
the ordinary scalar distance at twice the standardized displacement
(Theorem~\ref{thm:fibre}). The projection lower bound becomes an equality when
the effective Krylov rank is at most one (Corollary~\ref{cor:projections}).
No global projection identity is asserted for rank two or larger. These
results explain how much of the endpoint geometry can be reduced to a scalar
problem, and where genuinely multidimensional questions first arise.

\paragraph{Relationship to earlier geometric metrics.}
The direct Gaussian Fourier comparison in~\cite{MartinevskiP07} and the uniform dependence functional of~\cite{Daniusis2022,Daniusis2025} concern different endpoint functionals. The underlying homogeneous-plane extremal mechanism (conserved momentum and convex-control curves) belongs to the general sub-Finsler analysis of Ardentov--Lokutsievskiy--Sachkov~\cite{Ardentov2021}; we claim novelty only for the explicit Fourier norm, its integrated distance, the global minimizer classification for that norm, and the subsequent product/spectral results. The relative-covariance eigenvector reduction has a geometric analogue in Fisher--Rao studies~\cite{Lawson2023}, but uses a different tangent metric here. Thompson geometry describes the covariance-only sector, while Fisher--Rao assigns a quadratic Riemannian tangent norm; neither alone determines the mixed Fourier length. What is investigated here is the induced \emph{intrinsic} geometry, not a new definition of those existing objects.

\section{The Fourier length and affine normalization}

For \(P,Q\) on \(\R^d\) let
\[
\dF(P,Q)=\sup_{t\in\R^d}|\varphi_P(t)-\varphi_Q(t)|.
\]
For the nondegenerate Gaussian manifold \(\G_d=\{N(\mu,A):A\in\mathrm{SPD}_d\}\), let \(D_{\G_d}\) be the infimum of \(\dF\)-lengths of piecewise-\(C^1\) Gaussian paths. Differentiation of the characteristic-function embedding gives
\begin{equation}\label{eq:length}
L_F(\gamma)=\int\sup_t e^{-t^TA_s t/2}
\sqrt{(t^T\dot\mu_s)^2+\tfrac14(t^T\dot A_s t)^2}\,ds.
\end{equation}
Here and below, the tangent norm is denoted unambiguously by
\[
 \cf_A(v,H):=\sup_{t\in\R^d}e^{-t^TAt/2}
 \sqrt{(t^Tv)^2+\tfrac14(t^THt)^2},
 \qquad A\succ0,\quad H=H^T.
\]
The identity follows by differentiating the Gaussian map into $C_b(\R^d)$; uniform convergence of the differentiated Gaussian envelope justifies the supremum and the path-length formula.

\begin{proposition}[Directional representation of Gaussian Fourier speed]\label{prop:directional}
For any $A\succ0$, velocity $v$ and symmetric $H$,
\[
 \cf_A(v,H)=\sup_{\theta\in S^{d-1}}
 \cf_{\theta^TA\theta}(\theta^Tv,\theta^TH\theta).
\]
Here the norm on the right is the same Fourier tangent norm for a scalar Gaussian with variance $\theta^TA\theta$.
\end{proposition}
\begin{proof}
Every nonzero frequency has the form $t=r\theta$, where $r\in\R$ and $\theta$ is a unit vector. Substitution into the definition of $\cf_A$ gives precisely the scalar norm, followed by a supremum over $\theta$. No exchange of path infima is used.
\end{proof}

\begin{theorem}[Dimension collapse for a common covariance]\label{thm:dim}
For \(d\ge1\), \(A\succ0\), and \(\mu,\nu\in\R^d\), put \(a=\|A^{-1/2}(\mu-\nu)\|\). Then
\[
D_{\G_d}\bigl(N(\mu,A),N(\nu,A)\bigr)=
D_{\G_1}\bigl(N(0,1),N(a,1)\bigr)=:\mathfrak d(a).
\]
\end{theorem}
\begin{proof}
Invertible affine transformations preserve \(\dF\): in characteristic-function coordinates they cause a bijective linear reparametrization of frequencies and multiplication by a common unimodular phase. Whitening and rotation therefore reduce the endpoints to \(N(0,I_d)\) and \(N(ae_1,I_d)\). Projection on the first coordinate contracts \(\dF\), hence the length of every projected Gaussian path is bounded by the length of the original, giving \(D_d\ge D_1\). Conversely, lift any scalar Gaussian path \(N(x_s,y_s^2)\) to \(N(x_s e_1,\operatorname{diag}(y_s^2,I_{d-1}))\). Every difference of characteristic functions is the corresponding scalar difference times \(\exp(-\|t_\perp\|^2/2)\). The supremum is attained with \(t_\perp=0\), so \(\dF\)-distances and lengths agree along the lift. Thus \(D_d\le D_1\).
\end{proof}

\section{The homogeneous non-Riemannian Finsler metric}
Write a scalar Gaussian as \(N(x,y^2)\), with \(y>0\) the \emph{standard deviation}. From \eqref{eq:length},
\begin{equation}\label{eq:finsler}
F(x,y;v,h)=\frac{n(v,h)}{y},\qquad
n(v,h)^2=\max_{1\le q\le2}e^{-q}(qv^2+q^2h^2).
\end{equation}
The optimizing \(q\) is the unique root in \([1,2]\) of
\begin{equation}\label{eq:qcondition}
v^2(1-q)+h^2q(2-q)=0,
\end{equation}
with the endpoint conventions \(q=1\) when \(h=0\), \(q=2\) when \(v=0\).

\begin{lemma}[Strong convexity, completeness and minimizing paths]\label{lem:regular}
The norm \(n\) is smooth away from the origin, and the Hessian of \(n^2\) is positive definite there. The reversible Finsler metric \eqref{eq:finsler} is globally bi-Lipschitz equivalent to the hyperbolic metric \(\sqrt{dx^2/2+dy^2}/y\), and is geodesically complete. Every two points admit a smooth length-minimizing geodesic. Moreover, every nonconstant length-minimizing curve, reparametrized by constant arclength speed, is a smooth Finsler geodesic.
\end{lemma}
\begin{proof}
The objective in \eqref{eq:finsler} has a unique optimizer \(q\) for every nonzero velocity. Its critical equation is \(v^2(1-q)+h^2q(2-q)=0\); the derivative with respect to \(q\) at its root is strictly negative. The axis roots \(q=1\) when \(h=0\) and \(q=2\) when \(v=0\) are also simple (derivatives \(-v^2\) and \(-2h^2\), respectively), so the implicit-function theorem extends \(q\) smoothly through both axes. Thus the maximizing quadratic form and its envelope are smooth away from the zero velocity. Every quadratic form \(e^{-q}(qv^2+q^2h^2)\) for \(q\in[1,2]\) has a uniformly positive-definite Hessian in \((v,h)\). Their smooth supremum has a uniformly positive-definite Hessian, proving the strong Finsler convexity assertion. Substituting \(q=2\) gives
\[
\frac2e\frac{\sqrt{h^2+v^2/2}}{y}\le F.
\]
On the other hand, \(qe^{-q}\le1/e\) and \(q^2e^{-q}\le4/e^2<2/e\) for \(1\le q\le2\), hence the sharp uniform comparison is
\[
 F\le\sqrt{2/e}\,\frac{\sqrt{h^2+v^2/2}}y.
\]
Equality in this upper bound is attained for a pure location velocity \(h=0\).
The comparison with a complete proper hyperbolic metric implies completeness and properness of the Finsler distance. The classical Finsler Hopf--Rinow theorem and regularity of constant-speed minimizers for smooth strongly convex Finsler norms apply~\cite{BaoChernShen}; equivalently, first obtain a minimizer by compactness and lower semicontinuity and then use the local Tonelli regularity theorem. This last step applies to \emph{every} minimizing path, not only to a specially constructed extremal.
\end{proof}

\begin{theorem}[Improved hyperbolic bounds]\label{thm:hyp}
For \(a\ge0\),
\begin{equation}\label{eq:bounds}
\mathfrak d(a)\ge\max\left\{
\frac1{\sqrt e}\arcosh(1+a^2/2),
\frac2e\arcosh(1+a^2/4)\right\}.
\end{equation}
In particular, the explicit expand--translate--contract path gives \(\mathfrak d(a)\le\inf_{R\ge1}\{4\log R/e+a/(R\sqrt e)\}\), which together with \eqref{eq:bounds} yields \(\mathfrak d(a)=(4/e)\log a+O(1)\) as \(a\to\infty\).
\end{theorem}
\begin{proof}
For \(q=1\) and \(q=2\), formula \eqref{eq:finsler} implies
\[
F\ge e^{-1/2}\frac{\sqrt{v^2+h^2}}y,
\qquad F\ge\frac2e\frac{\sqrt{h^2+v^2/2}}y.
\]
The hyperbolic distance between points at height 1 with horizontal displacement \(b\) is \(\arcosh(1+b^2/2)\). Apply the comparison metrics, rescaling \(x\mapsto x/\sqrt2\) in the second case. The elementary upper bound is \(\inf_{R\ge1}\{4\log R/e+a/(R\sqrt e)\}\), which equals \((4/e)\log a+O(1)\) for large \(a\). The second bound has the same leading term.
\end{proof}

\begin{remark}[Why the norm is not Riemannian]\label{rem:nonriemann}
The squared values on the coordinate axes are $n(1,0)^2=1/e$ and $n(0,1)^2=4/e^2$. If $n^2$ were a quadratic form, symmetry under $v\mapsto-v$ and $h\mapsto-h$ would force $n(1,1)^2=1/e+4/e^2$. Instead, the radial optimum at $(1,1)$ solves $q^2-q-1=0$ and gives $n(1,1)^2=e^{-\phi}\phi^3$, $\phi=(1+\sqrt5)/2$, which is different. Thus the scalar Fourier metric is not Riemannian.
\end{remark}

\section{Universal curve and exact equal-variance distance}

\subsection*{Why the scalar reduction is global}
The radial variable in the characteristic-function norm can be eliminated exactly, leaving a smooth norm in the location and scale velocities. Translation invariance in the horizontal variable then gives a conserved momentum. It forces strict monotonicity of the location coordinate on every regular minimizing curve with different endpoint means. Consequently a minimizing curve cannot hide a vertical excursion or oscillate horizontally. The remaining Euler--Lagrange equation shows that every height critical point is a strict maximum. Together with existence from completeness, these properties turn the parametric solution below into a \emph{global} classification, including uniqueness. The construction is therefore stronger than merely integrating the local geodesic equations. The general conservation-law mechanism is part of classical homogeneous Finsler geometry~\cite{Ardentov2021}; the calculation here concerns the exact Fourier norm and its global Gaussian endpoint classification.

For \(0\le u<1\), define
\begin{align}
H(u)&=e^{-u^2/2}\sqrt{1-u^4},\label{eq:H}\\
X(u)&=u(1+u^2)e^{-u^2/2},\label{eq:X}\\
S(u)&=\frac1{\sqrt e}\left(2\int_0^u\frac{e^{-s^2/2}}{1-s^2}\,ds-u e^{-u^2/2}\right).\label{eq:S}
\end{align}
The functions \(H\), \(X\), \(S\) are respectively strictly decreasing from 1 to 0, strictly increasing from 0 to \(2/\sqrt e\), and strictly increasing from 0 to infinity.

\begin{theorem}[Exact equal-variance distance and unique geodesic]\label{thm:equal}
For \(a>0\), let
\begin{equation}\label{eq:u}
u(a)^2=\frac{2a^2}{a^2+4+\sqrt{a^4+24a^2+16}}\in(0,1),\quad
Y(a)=\frac1{H(u(a))}.
\end{equation}
Then
\begin{equation}\label{eq:dexact}
\boxed{\mathfrak d(a)=2S(u(a))=
\frac4{\sqrt e}\int_0^{u(a)}\frac{e^{-s^2/2}}{1-s^2}\,ds
-\frac2{\sqrt e}u(a)e^{-u(a)^2/2}.}
\end{equation}
At \(a=0\), \(\mathfrak d(0)=0\). For \(a>0\), the unique scalar minimizing curve has apex \((a/2,Y(a))\) and is the union of
\begin{equation}\label{eq:curve}
(x,y)=\bigl(a/2\pm Y(a)X(w),\ Y(a)H(w)\bigr),
\qquad 0\le w\le u(a),
\end{equation}
traversed from left to apex to right.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:regular}, a globally minimizing geodesic exists and every nonconstant length minimizer admits a smooth constant-speed geodesic parametrization. Because \(F\) is independent of \(x\), the horizontal momentum \(\partial n(\dot x,\dot y)/(y\partial\dot x)\) is constant. Since the envelope identity \(n(v,h)n_v(v,h)=v q_*(v,h)e^{-q_*(v,h)}\) shows that \(n_v(v,h)\) has the same sign as \(v\) and vanishes exactly for \(v=0\), this constant momentum cannot vanish for endpoints with different means. After orienting the path from the smaller to the larger mean it is positive, and hence \(\dot x>0\) along any regular minimizing geodesic; there can be no hidden vertical segment. Parametrize by \(x\), setting \(p=dy/dx\). The Beltrami first integral for \(\int n(1,y')/y\,dx\) is
\[
\frac{n(1,p)-p n_h(1,p)}y=\frac{n_v(1,p)}y=k>0.
\]
At any critical point \(p=0\), the Euler--Lagrange equation gives
\(y''=-n(1,0)/(y n_{hh}(1,0))=-1/y<0\); hence every critical point is a strict maximum. Since \(y\) equals 1 at both endpoints, the geodesic has exactly one interior apex \(Y>1\).

From \eqref{eq:qcondition},
\[
p^2=\frac{q-1}{q(2-q)},\qquad
n_v(1,p)=e^{-q/2}\sqrt{q(2-q)}.
\]
Put \(w=\sqrt{q-1}\in[0,1)\). At the apex \(q=1\) and \(k=e^{-1/2}/Y\); the first integral becomes
\[
y=Y e^{-w^2/2}\sqrt{1-w^4}=YH(w),\qquad
|y'|=\frac{w}{\sqrt{1-w^4}}.
\]
The derivative \(X'(w)=e^{-w^2/2}(1+2w^2-w^4)\), together with the last identities, gives the two branches \(x=x_c\pm YX(w)\). For endpoints at the same height the endpoint \(w\)-parameters coincide, so \(x_c=a/2\) and \(1=YH(u)\), \(a/2=YX(u)\). Eliminating \(Y\),
\[
\frac a2=\frac{X(u)}{H(u)}=u\sqrt{\frac{1+u^2}{1-u^2}}.
\]
This is strictly increasing from 0 to infinity. Squaring and solving \(a^2(1-u^2)=4u^2(1+u^2)\) yields \eqref{eq:u}. Along either branch the length derivative equals
\[
\frac{dL}{dw}=\frac1{\sqrt e}\,e^{-w^2/2}
\frac{1+2w^2-w^4}{1-w^2}=S'(w).
\]
Each branch has length \(S(u)\), proving \eqref{eq:dexact}. Since all global minimizers must satisfy these necessary equations, and they have a unique solution for given endpoints, the constructed geodesic is the unique global minimizer.
\end{proof}

\section{Exact geometry for arbitrary scalar Gaussian pairs}
\begin{theorem}[Arbitrary scalar means and variances]\label{thm:general}
Let \(G_i=N(x_i,y_i^2)\), with \(y_i>0\), and write \(a=|x_1-x_0|\), \(y_+=\max(y_0,y_1)\), \(y_-=\min(y_0,y_1)\). If \(a=0\),
\[D_{\G_1}(G_0,G_1)=\frac2e\left|\log\frac{y_1}{y_0}\right|.\]
For \(a>0\), define for \(Y\ge y_+\)
\[
u_i(Y)=H^{-1}(y_i/Y),\qquad B_i(Y)=YX(u_i(Y)),\qquad
 a_*=y_+X\bigl(H^{-1}(y_-/y_+)\bigr).
\]
Write \(B_+(Y)\) and \(B_-(Y)\) for the \(B_i(Y)\) corresponding respectively to \(y_+\) and \(y_-\). For \(a>0\), the exact distance is given by a \emph{unique scalar root} \(Y\), as follows:
\begin{enumerate}
\item If \(0<a<a_*\), \(Y>y_+\) is the unique root of \(a=|B_0(Y)-B_1(Y)|\), and
\[D_{\G_1}(G_0,G_1)=|S(u_0(Y))-S(u_1(Y))|.\]
The geodesic lies on one side of the apex of the continued universal curve.
\item If \(a>a_*\), \(Y>y_+\) is the unique root of \(a=B_0(Y)+B_1(Y)\), and
\[D_{\G_1}(G_0,G_1)=S(u_0(Y))+S(u_1(Y)).\]
The apex lies between the endpoints.
\item If \(a=a_*\), take \(Y=y_+\); one endpoint is at the apex and both expressions agree.
\end{enumerate}
For \(a>0\), every pair has a unique minimizing geodesic described by the corresponding branches of \eqref{eq:curve}, with horizontal translation and height \(Y\) adjusted as above. For \(a=0\), the unique minimizing geodesic is vertical.
\end{theorem}
\begin{proof}
By the conserved horizontal momentum argument of Theorem \ref{thm:equal}, every minimizer with $a>0$ has monotone $x$, at most one height apex, and is part of the universal curve. The constant $k>0$ from the Beltrami first integral determines a hypothetical continued apex $Y=e^{-1/2}/k$; at every point of the curve $y\le Y$, because $ky=n_v(1,p)=e^{-q/2}\sqrt{q(2-q)}\le e^{-1/2}$ for $1\le q\le2$. The two branches have horizontal distances from that apex $B_i(Y)=YX(H^{-1}(y_i/Y))$. An endpoint pair can lie on the same side of the continued apex (difference branch) or on opposite sides (sum branch); these alternatives cannot overlap except at the boundary $Y=y_+$, and the zero-horizontal-displacement case is dealt with separately. The endpoint displacement is the difference of their \(B_i\)'s if the apex lies beyond both endpoints, and the sum if it lies between them. At \(Y=y_+\) both expressions equal \(a_*\). The inverse \(H^{-1}\) is understood on \((0,1]\), and all derivatives below are taken for \(Y>y_+\); the limiting values at \(Y=y_+\) are continuous. Differentiating at fixed \(y_i\) yields
\[
 B_i'(Y)=e^{-u_i(Y)^2/2}\left(u_i(Y)+u_i(Y)^{-1}\right)>0.
\]
The right-hand side decreases strictly with \(u\in(0,1)\), with derivative
\(-e^{-u^2/2}(u^2+u^{-2})\). If \(y_-<y_+\) then \(u_->u_+\); since the displayed derivative strictly decreases in \(u\), the positive difference \(B_- - B_+\) decreases strictly from \(a_*\) to \(0\) as \(Y\) goes from \(y_+\) to infinity, whereas \(B_0+B_1\) increases strictly from \(a_*\) to infinity. When \(y_-=y_+\) the first case is empty (\(a_*=0\)), so there is no spurious zero-displacement branch. These are the unique possible branches for the required horizontal displacement. Lengths are the sums or differences of arc lengths \(S\). For \(a=0\), the conserved momentum is 0 and the path is vertical with length \(2/e\,|\log(y_1/y_0)|\).
\end{proof}

\section{Sharp asymptotics and strict concavity}
\begin{theorem}[Shape and refined asymptotics]\label{thm:asym}
The function \(\mathfrak d\) is smooth, strictly increasing, and strictly concave for \(a>0\). Precisely,
\begin{equation}\label{eq:dprime}
\mathfrak d'(a)=\frac1{\sqrt e}H(u(a))=\frac1{\sqrt e\,Y(a)}.
\end{equation}
The local and large-separation expansions are
\begin{align}
\mathfrak d(a)&=\frac1{\sqrt e}
\left(a-\frac{a^3}{24}+\frac{a^5}{128}+O(a^7)\right),\qquad a\downarrow0,\\
\mathfrak d(a)&=\frac4e\log a+C_F+\frac8{ea^2}+O(a^{-4}),\qquad a\to\infty,\label{eq:asym}
\end{align}
where the universal constant is
\begin{equation}\label{eq:constant}
C_F=-\frac2e(1+\log2)+\frac4{\sqrt e}\int_0^1
\frac{e^{-s^2/2}-e^{-1/2}}{1-s^2}\,ds\simeq-0.36909237171982812947.
\end{equation}
Also \(Y(a)\sim \sqrt e\,a/4\), and \(\mathfrak d(a)<a/\sqrt e\) for all \(a>0\).
\end{theorem}
\begin{proof}
Differentiate \eqref{eq:dexact} in the parameter \(u\), using
\(a(u)=2u(1+u^2)/\sqrt{1-u^4}\); this gives \eqref{eq:dprime}. Since \(u(a)\) increases and \(H\) strictly decreases, \(\mathfrak d'\) is positive and strictly decreasing. Moreover \(\mathfrak d'(0+)=e^{-1/2}\); integration proves the strict horizontal-path inequality. The small-\(a\) series follows by Taylor expansion and inversion of \(a(u)\).

For large \(a\), the algebraic relation gives
\(u^2=1-8a^{-2}+96a^{-4}+O(a^{-6})\). Decompose the integral in \eqref{eq:dexact} as
\[
\int_0^u\frac{e^{-s^2/2}}{1-s^2}\,ds
=e^{-1/2}\artanh(u)+
\int_0^u\frac{e^{-s^2/2}-e^{-1/2}}{1-s^2}\,ds.
\]
The second term tends to an absolutely convergent integral at 1, whereas \(\artanh(u)=\log a-\frac12\log2+O(a^{-2})\). This identifies \(C_F\). For the next term, expand \eqref{eq:dprime} to obtain
\(\mathfrak d'(a)=4/(ea)-16/(ea^3)+O(a^{-5})\), and integrate with the already identified constant. Finally \(Y=1/H(u)\sim\sqrt e\,a/4\).
\end{proof}

\section{Covariance geometry and the block maximum}
The covariance-only tangent is explicit and supplies the reference geometry needed for products.
\begin{proposition}[Covariance-only Fourier length]\label{prop:covariance}
For any $A,B\in\SPD_d$ and common mean $\mu$,
\begin{equation}\label{eq:thompson}
D_d(N(\mu,A),N(\mu,B))=\frac1e d_T(A,B),\qquad
 d_T(A,B)=\|\log(A^{-1/2}BA^{-1/2})\|_{\op}.
\end{equation}
\end{proposition}
\begin{proof}
For pure covariance velocity $K$, the radial supremum in the tangent formula gives
$\mathcal N_A(0,K)=e^{-1}\|A^{-1/2}KA^{-1/2}\|_{\op}$.
Since the tangent norm with both mean and covariance velocity dominates this expression, every connecting Gaussian path has length at least $e^{-1}d_T(A,B)$. For completeness, if $C(s)$ is a positive-definite covariance path, then for every fixed $x\ne0$,
\[
 \left|\frac{d}{ds}\log(x^TC(s)x)\right|
 =\left|\frac{x^T\dot C(s)x}{x^TC(s)x}\right|
 \le\|C(s)^{-1/2}\dot C(s)C(s)^{-1/2}\|_{\op}.
\]
Integrating and taking the supremum over $x\ne0$ gives
\[
\|\log(A^{-1/2}BA^{-1/2})\|_{\op}
\le \int\|C(s)^{-1/2}\dot C(s)C(s)^{-1/2}\|_{\op}\,ds.
\]
Since generalized Rayleigh quotients attain the extreme eigenvalues of $M=A^{-1/2}BA^{-1/2}$, we have
\[
\begin{aligned}
\sup_{x\ne0}\left|\log\frac{x^TBx}{x^TAx}\right|
 &=\max\{|\log\lambda_{\min}(M)|,|\log\lambda_{\max}(M)|\}\\
 &=\|\log M\|_{\op}.
\end{aligned}
\]
This argument uses no commutativity of the covariances. The positive-definite path
\[
 A(s)=A^{1/2}(A^{-1/2}BA^{-1/2})^sA^{1/2}
\]
with constant mean has length exactly $e^{-1}d_T(A,B)$: indeed $A(s)^{-1}\dot A(s)$ is similar to $\log M$, so the Thompson speed is the constant $\|\log M\|_{\op}$. This proves the identity.
\end{proof}
The covariance-sector interpretation uses the classical Thompson metric~\cite{Thompson1963,Mostajeran2024}, whose geodesic nonuniqueness is studied in~\cite{LemmensRoelands2015}. The equality above is an identity for the \emph{intrinsic length}, not for the direct Fourier distance. The latter has the bounded covariance-only value $h(e^{d_T(A,B)})$ in the Gaussian example of~\cite{MartinevskiP07}, where $h(q)=|q-1|q^{-q/(q-1)}$ for $q\ne1$ and $h(1)=0$. In contrast, the intrinsic value $d_T(A,B)/e$ is unbounded. These statements are therefore not alternative presentations of the same theorem.
For later use, the scalar fixed-covariance result above reads
\begin{equation}\label{eq:fixedcov}
D_d(N(\mu,A),N(\nu,A))=\mathfrak d(\|A^{-1/2}(\nu-\mu)\|).
\end{equation}
\subsection{The exact block-max identity}

\begin{lemma}[Exact tangent decomposition]\label{lem:block}
Let $A\in\SPD_k$, $C\in\SPD_m$, $v\in\mathbb R^k$ and symmetric $H,K$.
Then
\begin{equation}\label{eq:block}
 \cf_{A\oplus C}((v,0),H\oplus K)
 =\max\left\{\cf_A(v,H),\frac1e\|C^{-1/2}KC^{-1/2}\|_{\op}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Whiten the two blocks and write $w=A^{-1/2}v$, $J=A^{-1/2}HA^{-1/2}$,
$E=C^{-1/2}KC^{-1/2}$. A frequency is
$r(\sqrt s\,p,\sqrt{1-s}\,q)$ with $r\ge0$, $0\le s\le1$ and unit
vectors $p\in\mathbb R^k$, $q\in\mathbb R^m$; the endpoint values $s=0,1$
are included. Let $\alpha=p^Tw$, $\beta=p^TJp$, $\chi=q^TEq$.
The square of the Fourier tangent integrand is
\[
 e^{-r^2}\left[r^2s\alpha^2+\frac{r^4}{4}
     \big(s\beta+(1-s)\chi\big)^2\right].
\]
For fixed $r,p,q$ this is convex in $s$: its $s^2$ coefficient is
$e^{-r^2}r^4(\beta-\chi)^2/4\ge0$. Its maximum on $[0,1]$
therefore occurs at $s=0$ or $s=1$. The endpoint $s=1$ gives
$\cf_A(v,H)^2$, while $s=0$ gives $e^{-2}\|E\|_{\op}^2$, after maximizing
over $r,p,q$, because $\sup_{r\ge0}r^2e^{-r^2/2}=2/e$.
Both endpoints are actual frequency choices, which also gives the reverse
inequality.
\end{proof}
\begin{remark}
The passive-mean-velocity-zero assumption is essential. The lemma concerns
tangent norms and intrinsic paths, not a factorization of \emph{finite direct}
Fourier distances for arbitrary Gaussian products.
\end{remark}

\begin{theorem}[Exact max-product intrinsic distance]\label{thm:product}
Let
\[
 P_i=N\left(\binom{\mu_i}{\eta},A_i\oplus C_i\right),\quad i=0,1,
\]
where $A_i\in\SPD_k$, $C_i\in\SPD_m$ and $\eta$ is a fixed passive mean.
Then
\begin{equation}\label{eq:prodD}
 D_{k+m}(P_0,P_1)=\max\left\{
 D_k(N(\mu_0,A_0),N(\mu_1,A_1)),\frac1e d_T(C_0,C_1)
 \right\}.
\end{equation}
\end{theorem}
\begin{proof}
Project any full Gaussian path onto the two marginals. Each projected
Fourier length is no greater than the original full length, hence the
full intrinsic distance is bounded below by the two marginal intrinsic
distances. Equation \eqref{eq:thompson} gives the passive one, even
allowing competing full paths to change intermediate passive means.

For the opposite bound choose an active piecewise-smooth path with length
approaching its intrinsic distance, and a passive Thompson geodesic
$C(s)=C_0^{1/2}(C_0^{-1/2}C_1C_0^{-1/2})^sC_0^{1/2}$.
Let $L_A$ and $L_C$ be their Fourier lengths. If $L_A>0$, write $\ell_A(s)$ for the cumulative active length and use the passive path $C(\ell_A(s)/L_A)$. Both factors are piecewise-$C^1$, including possible flat intervals of $\ell_A$. The two factor speeds are $\ell_A'(s)$ and $(L_C/L_A)\ell_A'(s)$; by Lemma~\ref{lem:block}, the product speed is $\ell_A'(s)\max\{1,L_C/L_A\}$. Thus its length is exactly $\max\{L_A,L_C\}$. If $L_A=0$, keep the active factor constant and traverse the passive geodesic, obtaining length $L_C$. Taking the active infimum gives the matching upper bound.
\end{proof}

\subsection*{Why frequency-energy convexity is decisive}
In a block-diagonal Gaussian product, a general frequency has energy in both blocks. At first sight that might make the joint speed larger than either component speed. After fixing the directions within the blocks, however, the \emph{squared} speed is convex as a function of the fraction of total frequency energy put in the passive block. The maximum over that fraction must occur at an endpoint: every maximizing frequency may be chosen to live entirely in one block. The tangent identity is then promoted to a distance identity by synchronizing component paths with constant speeds. Competing joining paths are allowed to be fully coupled; marginal projection gives the lower bound without constraining those competitors.

\section{Spectral reduction and exact mixed classes}
\begin{theorem}[Krylov reduction for every Gaussian pair]\label{thm:krylov}
For $P=N(\mu,A)$, $Q=N(\nu,B)$, define
\[
 M=A^{-1/2}BA^{-1/2},\qquad v=A^{-1/2}(\nu-\mu),\qquad
 S=\operatorname{span}\{v,Mv,\ldots,M^{d-1}v\}.
\]
Let $r=\dim S$. Relative to $S\oplus S^\perp$, let $M_S$, $M_{S^\perp}$
denote the SPD diagonal blocks of $M$ and let $v_S=v|_S$. Then
\begin{equation}\label{eq:krylov}
 D_d(P,Q)=\max\left\{
 D_r(N(0,I_S),N(v_S,M_S)),
 \frac1e\|\log M_{S^\perp}\|_{\op}\right\}.
\end{equation}
The first (respectively second) term is taken as zero for a zero-dimensional
active (respectively passive) space. Moreover
\[
 \boxed{r=\#\{\lambda\in\operatorname{spec}(M)
       \text{ distinct}:\Pi_\lambda v\ne0\}},
\]
where $\Pi_\lambda$ is the orthogonal spectral projector.
\end{theorem}
\begin{proof}
By Cayley--Hamilton $S$ is $M$-invariant; since $M$ is symmetric,
$S^\perp$ is also invariant. Apply affine whitening of $A$, translate
$\mu$ to zero, and rotate to the orthonormal splitting $S\oplus S^\perp$.
The endpoints become
$N(0,I_S\oplus I_{S^\perp})$ and
$N((v_S,0),M_S\oplus M_{S^\perp})$.
Theorem \ref{thm:product} proves \eqref{eq:krylov}.
For the dimension statement, spectral decomposition gives
$M^jv=\sum_{\lambda}\lambda^j\Pi_\lambda v$.
Lagrange/Vandermonde interpolation over the distinct eigenvalues
expresses each nonzero $\Pi_\lambda v$ in the span of $v,Mv,\ldots$.
The nonzero projections are mutually orthogonal and linearly
independent, so their number equals $r$.
\end{proof}

\begin{corollary}[Relative-covariance eigenvector class]\label{cor:eigen}
If $v\ne0$ and $Mv=\lambda v$, set $a=\|v\|$ and split
$M=\lambda\oplus M_\perp$ with the first axis along $v$. Then
\[
 \boxed{D_d(P,Q)=\max\left\{D_1(N(0,1),N(a,\lambda)),
          \frac1e\|\log M_\perp\|_{\op}\right\}.}
\]
In particular, if $B=cA$ ($c>0$), then
\[
 \boxed{D_d(N(\mu,A),N(\nu,cA))=
 D_1(N(0,1),N(\|A^{-1/2}(\nu-\mu)\|,c)).}
\]
\end{corollary}
\begin{proof}
For an eigenvector $v$, the Krylov space has dimension one.
The homothetic claim follows because the passive Thompson cost is
$|\log c|/e$, which the scalar intrinsic distance already dominates by
the covariance-only tangent lower bound in Proposition~\ref{prop:covariance} (in dimension one).
\end{proof}

\begin{corollary}[Exactly solved transverse covariance change]\label{cor:transverse}
For $P=N(0,I_2)$ and $Q=N((a,0),\operatorname{diag}(1,e^2))$,
\[
 \boxed{D_2(P,Q)=\max\{\mathfrak d(|a|),2/e\}.}
\]
The unique transition for $a\ge0$ is $a_*=\mathfrak d^{-1}(2/e)$.
\end{corollary}
\begin{proof}
The first coordinate is the one-dimensional active mean sector, whereas
$M_\perp=e^2$ acts solely in the passive second coordinate. The exact
max-product formula in Corollary~\ref{cor:eigen} gives the displayed
identity. Since $\mathfrak d$ is continuous and strictly increasing from
$0$ to infinity by Theorems~\ref{thm:equal} and~\ref{thm:asym},
$\mathfrak d(a)=2/e$ has exactly one solution for $a\ge0$.
\end{proof}

\begin{corollary}[One-dimensional projection bound and exact rank-one case]\label{cor:projections}
For arbitrary nondegenerate Gaussian endpoints $P=N(\mu,A)$, $Q=N(\nu,B)$,
\[
 \mathfrak D(P,Q):=\sup_{\|\theta\|=1}
 D_1\bigl(N(\theta^T\mu,\theta^TA\theta),
          N(\theta^T\nu,\theta^TB\theta)\bigr)\le D_d(P,Q).
\]
Equality holds when the Krylov subspace in Theorem~\ref{thm:krylov} has dimension at most one; in particular, it holds in the pure-mean and pure-covariance sectors and when the whitened displacement is a relative-covariance eigenvector.
\end{corollary}
\begin{proof}
The restriction of a joint characteristic function to the line $t=s\theta$ is the characteristic function of the scalar projection. Every projected length is therefore no greater than its joint length, proving the inequality. Let $M=A^{-1/2}BA^{-1/2}$. For $r=0$, let $f$ be an eigenvector of $M$ with maximal $|\log\lambda_f|$ and take $\theta=A^{-1/2}f/\|A^{-1/2}f\|$; its scalar projection realizes the Thompson distance by affine invariance. For $r=1$, let $e=v/\|v\|$ and take $\theta=A^{-1/2}e/\|A^{-1/2}e\|$. This projected scalar endpoint pair is affinely equivalent to $N(0,1)$ and $N(\|v\|,\lambda_e)$, so it realizes the active distance. If $S^\perp\ne\{0\}$, choose an eigenvector $f\in S^\perp$ with maximal $|\log\lambda_f|$ and take $\theta=A^{-1/2}f/\|A^{-1/2}f\|$; since $f^Tv=0$, this projected pair is covariance-only and realizes the passive Thompson term. Thus Theorem~\ref{thm:krylov} gives equality.
\end{proof}
\begin{remark}[A coordinate-free Krylov rank test]\label{rem:krylovinvariant}
With $\delta=\nu-\mu$, the effective dimension also equals
\[
 r=\operatorname{rank}\bigl[\delta,BA^{-1}\delta,(BA^{-1})^2\delta,
 \ldots,(BA^{-1})^{d-1}\delta\bigr].
\]
Indeed $M^jv=A^{-1/2}(BA^{-1})^j\delta$. This formulation avoids computing a matrix square root merely to test the rank. When $\delta\ne0$, the condition $r=1$ is $BA^{-1}\delta=\lambda\delta$, equivalently $B(A^{-1}\delta)=\lambda A(A^{-1}\delta)$. For $\delta=0$, one has $r=0$.
\end{remark}

\section{Global existence, degeneracy and stability}
\begin{theorem}[Proper geodesic metric space]\label{thm:proper}
For each finite $d$, $(\G_d,D_d)$ is a proper length metric space.
Consequently every pair of nondegenerate Gaussian laws admits a
minimizing metric geodesic. Smoothness and uniqueness are not asserted.
\end{theorem}
\begin{proof}
Fix $P_0=N(\mu_0,A_0)$, write $Q=N(\nu,B)$ and put
$a=\|A_0^{-1/2}(\nu-\mu_0)\|$, $t=d_T(A_0,B)/e$.
The covariance-only tangent lower bound in \eqref{eq:length} implies
$t\le D_d(P_0,Q)$. By inserting $N(\nu,A_0)$ into a triangle and using
\eqref{eq:fixedcov} and \eqref{eq:thompson},
\[
 \mathfrak d(a)\le D_d(P_0,Q)+t\le2D_d(P_0,Q).
\]
Since $\mathfrak d$ is increasing and unbounded, a closed intrinsic
ball of radius $R$ is contained in an ordinary parameter-bounded set,
with the covariance eigenvalues bounded away from zero and infinity:
$\|\log(A_0^{-1/2}BA_0^{-1/2})\|_{\op}\le eR$ and
$a\le\mathfrak d^{-1}(2R)$. Conversely, the triangle path via
$N(\nu,A_0)$ gives
\[
 D_d(P_0,Q)\le a/\sqrt e +d_T(A_0,B)/e,
\]
so $D_d$ has the same topology as the standard finite-dimensional
parameter coordinates. Closed $D_d$-balls therefore are closed subsets
of the displayed compact Euclidean parameter set, hence compact.
A continuous positive tangent norm induces the corresponding intrinsic
length metric (piecewise-smooth paths approximate absolutely continuous
ones on compact charts). The standard Hopf--Rinow theorem for proper length spaces~\cite{BBI} completes the proof.
\end{proof}

\begin{lemma}[Local length compatibility]\label{lem:local}
In Gaussian parameter coordinates $p=(\mu,A)$, the tangent map
$F(p,h)=\cf_A(h_\mu,h_A)$ is a continuous norm in $h$.
Its intrinsic distance satisfies
\[
 D_d(p,p+h)=F(p,h)+o(\|h\|)\qquad(h\to0).
\]
Consequently, for every locally absolutely continuous parameter curve,
its $D_d$-metric derivative equals $F(\gamma,\dot\gamma)$ almost
everywhere, and its intrinsic length is the integral of $F$.
\end{lemma}
\begin{proof}
Continuity and positivity imply uniform equivalence of $F(p,\cdot)$
with the Euclidean norm on compact coordinate balls. The straight-line
path yields $D_d(p,p+h)\le F(p,h)+o(\|h\|)$.
To obtain the opposite inequality, fix an arbitrarily small coordinate
ball about $p$. Any path leaving this ball has a fixed positive lower
length bound, whereas the straight-line bound is $O(\|h\|)$; hence
near-optimal paths stay inside the ball for small $h$. By continuity,
there $F(z,\xi)\ge(1-\varepsilon)F(p,\xi)$ for all $\xi$.
Using the triangle inequality in the fixed norm $F(p,\cdot)$, such a
path has length at least $(1-\varepsilon)F(p,h)$. Shrink the ball to
let $\varepsilon\downarrow0$.
The metric derivative conclusion follows from differentiability of
absolutely continuous parameter curves almost everywhere. Uniform
norm continuity and polygonal approximation on compact charts give the
same infimum using piecewise smooth curves or absolutely continuous
curves, establishing the asserted length compatibility.
\end{proof}

\begin{theorem}[Many shortest paths]\label{thm:multi}
If $d\ge2$, $A\succ0$, and $\mu\ne\nu$, there are infinitely many
distinct minimizing paths between $N(\mu,A)$ and $N(\nu,A)$.
\end{theorem}
\begin{proof}
Whiten and rotate so that the endpoints are $N(0,I_d)$ and
$N(ae_1,I_d)$ with $a>0$. Parameterize the scalar minimizing
location--scale path $(x(s),y(s))$ by constant Fourier speed
$L=\mathfrak d(a)$. On a passive second coordinate choose the standard
deviation $z_\varepsilon(s)=\exp(\varepsilon\sin(2\pi s))$.
The passive covariance-only speed is
$e^{-1}|(\log z_\varepsilon^2)'|=
(4\pi\varepsilon/e)|\cos(2\pi s)|$.
For $0<\varepsilon<eL/(4\pi)$, the block path
\[
 N\bigl(x(s)e_1,\operatorname{diag}(y(s)^2,z_\varepsilon(s)^2,
 1,\ldots,1)\bigr)
\]
has full speed $L$ by Lemma \ref{lem:block}. Its endpoints are fixed;
its length equals the lower bound $\mathfrak d(a)$.
Every distinct $\varepsilon$ yields a different minimizer.
\end{proof}

\begin{theorem}[Stability under covariance perturbations]\label{thm:stable}
For $P=N(\mu,A)$, $Q=N(\nu,B)$ let
$a_A=\|A^{-1/2}(\nu-\mu)\|$, $a_B=\|B^{-1/2}(\nu-\mu)\|$,
and $t=d_T(A,B)/e$. Then
\[
 \boxed{\big|D_d(P,Q)-\mathfrak d(a_A)\big|\le t,\qquad
        \big|D_d(P,Q)-\mathfrak d(a_B)\big|\le t.}
\]
Consequently, for fixed $A,B\succ0$ and nonzero $w$,
\[
 D_d(N(\mu,A),N(\mu+aw,B))=(4/e)\log a+O_{A,B,w}(1)
 \qquad (a\to\infty).
\]
\end{theorem}
\begin{proof}
Apply both directions of the triangle inequality through
$N(\nu,A)$ and $N(\mu,B)$, respectively. The connecting covariance-only
legs cost exactly $t$; the location-only legs cost the respective
$\mathfrak d$ terms by \eqref{eq:fixedcov}. Invoke the scalar asymptotic.
\end{proof}

\section{A free terminal covariance: distance to a Gaussian mean fibre}
The intrinsic distance between Gaussian laws can also be minimized over their terminal covariance while fixing the terminal mean. The following exact answer is a direct geometric consequence of reflection symmetry and the scalar midpoint, rather than a separate differential-equation calculation.
\begin{theorem}[Exact distance to a fixed-mean fibre]\label{thm:fibre}
Let $A\succ0$ and $a=\|A^{-1/2}(\nu-\mu)\|$. Then
\[
 \boxed{\inf_{B\succ0}D_d\bigl(N(\mu,A),N(\nu,B)\bigr)
 =\frac12\,\mathfrak d(2a).}
\]
The infimum is attained. For $d=1$ and $a>0$, the minimizing terminal covariance is unique and its standard deviation is $\sqrt A\,Y(2a)$, with $Y$ from Theorem~\ref{thm:equal}.
\end{theorem}
\begin{proof}
Put $P=N(\mu,A)$ and $Q=N(\nu,B)$. Reflection about the target mean, $T(x)=2\nu-x$, preserves Fourier lengths, fixes $Q$, and maps $P$ to $P'=N(2\nu-\mu,A)$. Therefore the triangle inequality yields
\[
 \mathfrak d(2a)=D_d(P,P')\le D_d(P,Q)+D_d(Q,P')=2D_d(P,Q),
\]
where Theorem~\ref{thm:dim} gives the first equality. For the reverse inequality, whiten $A$ and align $\nu-\mu$ with the first axis. The unique scalar path from $N(0,1)$ to $N(2a,1)$ has a reflection-symmetric midpoint at mean $a$ and standard deviation $Y(2a)$. Lift its first half with all passive coordinates fixed; this reaches a Gaussian with mean $\nu$ and length $\mathfrak d(2a)/2$, establishing attainment. In dimension one, a minimizing path from $P$ to a terminal optimizer $Q$ exists by Lemma~\ref{lem:regular}. Equality in the triangle inequality makes its concatenation with the reflected minimizing path from $Q$ to $P'$ a minimizing scalar path between $P$ and $P'$. By Theorem~\ref{thm:equal} this path is unique, with a strictly monotone mean coordinate, so its only point with mean $\nu$ is the apex. Consequently the terminal variance is uniquely determined.
\end{proof}
\begin{remark}
When $d\ge2$ and $a>0$, terminal covariance minimizers need not be unique. In coordinates whitened at the initial law, a passive covariance block $C$ can vary without increasing the optimal distance whenever $d_T(I_{d-1},C)\le e\,\mathfrak d(2a)/2$, by Theorem~\ref{thm:product}.
\end{remark}

\section{Worked examples: what the formulas compute}
The following cases distinguish three different kinds of simplification:
a scalar detour through larger variance, a covariance-only motion that is
absorbed by another component, and a reduction that remains valid for
noncommuting original covariance matrices. These are statements about the
intrinsic length of Gaussian paths, not formulas for their Fourier chords.
\paragraph{Translation with covariance allowed to move.}
For any $d\ge1$, any $A\succ0$ and $\nu\ne\mu$, let $a=\|A^{-1/2}(\nu-\mu)\|$. The exact distance equals $\mathfrak d(a)$, irrespective of $d$. A straight path with fixed covariance has length $a/\sqrt e$, strictly larger than $\mathfrak d(a)$. This gives an elementary concrete manifestation of intrinsic-versus-extrinsic geometry: although the endpoints have identical covariance, their shortest Gaussian route changes covariance in the middle.

\paragraph{A transverse covariance change at no extra cost.}
The pair $N(0,I_2)$ and $N((a,0),\operatorname{diag}(1,e^2))$ has distance $\max\{\mathfrak d(|a|),2/e\}$. As the translation increases past the unique solution of $\mathfrak d(a)=2/e$, the additional second-coordinate covariance displacement costs no additional length. This is a simultaneous-path effect, not a statement that the covariance-only distance is zero.

\paragraph{A genuinely noncommuting covariance pair.}
Take
\[
 A=\begin{pmatrix}2&1\\1&2\end{pmatrix},\quad
 M=\operatorname{diag}(1,e^2),\quad
 B=A^{1/2}MA^{1/2},\quad
 \mu=0,\quad \nu=A^{1/2}(a,0)^T.
\]
Then $A$ and $B$ do not commute: indeed $[A,B]=A^{1/2}[A,M]A^{1/2}\ne0$. Nevertheless, the relative-covariance mean displacement is an eigenvector of $M$, so Corollary~\ref{cor:eigen} gives the explicit answer
\[
 D_2(N(0,A),N(\nu,B))=\max\{\mathfrak d(|a|),2/e\}.
\]
No simultaneous diagonalization of the \emph{original} covariance pair is needed.

\paragraph{Dimension four with a one-dimensional active factor.}
In whitened coordinates consider $N(0,I_4)$ and $N(ae_1,\operatorname{diag}(e^{-1},e^2,e^2,e^{-3}))$. The Krylov space of $ae_1$ has dimension one, whereas the other three directions are passive. Hence
\[
 D_4=\max\left\{D_1(N(0,1),N(|a|,e^{-1})),\frac3e\right\}.
\]
The scalar first term is determined by Theorem~\ref{thm:general}. This reduction illustrates why the number of distinct eigenvalues carrying a nonzero mean component, rather than the ambient dimension, is the relevant complexity parameter.

\section{Interpretation and remaining geometric questions}
The product formula does not imply that the direct distance between two arbitrary Gaussian products equals a maximum; it is an identity for \emph{intrinsic lengths}. The Krylov factor identifies the active mean--covariance subproblem relevant to the endpoint \emph{value}; recovering every minimizing path may require more information. The first unreduced mixed class has two distinct relative covariance eigenvalues and nonzero mean displacement along both eigendirections.

The induced Finsler geometry here is not a constant rescaling of the Fisher--Rao geometry of normal laws~\cite{Lawson2023}. For pure standard-deviation and pure location velocities, respectively, the Fourier tangent coefficients are $2/e$ and $1/\sqrt e$, while Fisher--Rao has a different ratio. The covariance-only Thompson comparison is established background, not a claim of discovering the Thompson metric. The mixed spectral and geodesic statements, rather than known Gaussian dependence formulas, are the subject of this paper.

The geometry of genuinely coupled shear paths is a separate problem: determining whether a nonzero covariance shear can preserve scalar geodesic length calls for a different frequency-contact analysis, not a longer appendix to the present spectral reduction.
\paragraph{Related manuscript.} The separate free-shear Fourier contact problem is studied in the companion manuscript~\cite{MartinevskiP27}; no result of that companion is used as a proof premise here.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}